\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\usepackage{tikz}

\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\Ad}{\operatorname{Ad}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from a Short Exchange},pdfsubject={QR24 v2. Local tomography and the angular length of physical exchange},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from a Short Exchange}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How much of quantum theory can be inferred from one continuous physical exchange? We study finite-dimensional causal theories in which identical sites generate all system types. During the exchange, two pair states with identical product statistics must retain identical product statistics. These statistics need not determine the pair state. We measure length by accumulating the largest rotation angle of each increment. If the exchange is available beside one idle site and the motion of the pair statistics has length below $2\pi$, the cones of product statistics on all powers are complex quantum cones. To decide if any state information is missing, one must also control the full motion with spectators. If product measurements first fail to separate states at $k$ sites, an exchange through $k+2$ sites costs at least an additional $\pi$ already at $k+1$. The allowance of two sites is independent of dimension. Full lengths below $2\pi$ at unbounded widths force local tomography and give all finite quantum instruments in operational closure. We characterize exact implementation and exhibit equality examples at every first failure $k\ge2$.
\end{abstract}

\section{Introduction}

Two laboratories exchange their systems by running a continuous interaction. At the end, every correlation with a third laboratory must have followed the correct system. How much motion could the interaction have made in degrees of freedom that separate measurements in the two laboratories cannot see?

Even if every experiment on a pair agreed with quantum theory, an extra state coordinate might first appear on three, ten or a hundred sites. We use the exchange on a larger register and compare two angular lengths. The first records the motion of the table of product statistics of the active pair. The second records the motion on all state differences on the register. In the presence of a hidden coordinate the second length must include an additional half turn.

The endpoint alone cannot detect the extra length. A swap has order two and hence angular displacement at most $\pi$, even on the largest register. We add the maximal rotation angles of successive increments before taking the supremum over time partitions. A hidden rotation cannot cancel the visible one in this sum. The proof has to explain why the two rotations act on separate tensor factors in the first place.

\paragraph{What is assumed about a pair?}
If two initial pair states give the same product statistics, they must still give the same product statistics at each time during this exchange. This condition concerns one dynamics. It is automatic if product measurements already separate pair states. We exhibit a theory with a hidden bit on the pair that meets the condition, and another theory in which an exchange has length $\pi$ but violates it. The reconstruction assumes neither purification nor purity of independent products.

\paragraph{Relation to earlier results.}
Barnum and Wilce \cite{bw} assume local tomography in a Jordan setting. De la Torre et al.\ \cite{interaction48ref} start from local quantum structure and local tomography in their result on interacting qubits. Nakahira \cite{nakahira} uses local equivalence and purification. We instead constrain the whole path to a specified permutation, including its action beside idle systems. Even complete knowledge of the product statistics of the active pair does not supply a bound on the motion with spectators. Limited holism \cite{hardy20}, symmetry restrictions \cite{twirl} and other composition rules \cite{ep} illustrate why one should distinguish these data.

The additional half turn and the strict $2\pi$ threshold for a tomographically local pair with one common exchange at every width are Theorems~69.2 and~69.3 of \cite{unified}. That work also contains the real-form and lifting arguments, the normalized control argument, and the basis of the examples in Sections~68.1--68.2 and~69.11. We develop the proof here for a quotient of the pair state space. The length comparison changes, as an example below shows. A Lie algebra construction at adjacent widths replaces stabilization. It yields a dimension-independent finite bound, allows different paths at different cutoffs and separates reconstruction on the tables from separation of the states. For the larger register we need the representation only on a subspace selected by one independently supplied site.

Related work uses a replay experiment \cite{qr09}, curvature of a response table \cite{qr11} or a semigroup interaction and a spanning condition \cite{qr12}. We require none of these tests. Under other interaction assumptions, \cite[Theorem~1]{qr21} implements projected instruments on the full state spaces. Our three-site result uses a physical exchange and specifies only the induced maps on tables. In particular, it does not assert that the projection $i_n\pi_n$ is physical. The proofs below include the requisite steps from the earlier manuscripts.

\section{The experiment and the results}\label{sec:main}

\subsection{State spaces and placements}
We specify our finite-dimensional causal framework explicitly. It is related to \cite[Appendix~A]{nakahira}, but we omit the requirement of a perfectly distinguishable pair until the exact readout question. Each type $X$ has a closed pointed generating cone in a finite-dimensional real space $V_X$. Its unique deterministic effect $u_X$ is strictly positive on nonzero positive vectors. The normalized base $\Omega_X$ is compact, all its states are available as deterministic preparations, and physical binary effects separate states. An event is a branch of a jointly available finite test. It acts linearly and positively beside every idle system, with mass equal to its outcome probability. The sum of the branches is a channel, preserving mass on all extensions. Effects are destructive events. A deterministic effect discards the system. We do not identify all positive maps with physical events.

We use a trivial type, bilinear sequential and independent composition, interchange of disjoint operations, structural permutations, classical randomization, conditioning and coarse graining. Discards multiply, operations are natural under relabelling, and probabilities on independent experiments multiply. An event includes its actions beside spectators. Equality on the isolated input alone need not persist there. Independent placement of preparations is bilinear on the state spans. By an actual test we mean one available in the theory, allowing finite circuits and finite classical decision trees. Limits and postselection on a successful branch do not count as deterministic implementations. A site $A$ generates the system types, meaning that every type has an available complement $Z$ with a physical reversible identification $XZ\simeq A^a$ for some $a$. We use $\boxtimes$ for independent preparation and $\otimes$ in vector-space identities for the ordinary tensor product.

Write $V=V_A$, $m=\dim V>1$, $V_n=V_{A^n}$ and $d_n=\dim V_n$. Independent inputs and products of effects give
\begin{equation}\label{eq:table}
 i_n:V^{\otimes n}\longrightarrow V_n,\qquad
 \pi_n:V_n\longrightarrow V^{\otimes n},\qquad \pi_n i_n=I .
\end{equation}
To define $\pi_n$, evaluate all products of effects. These span the dual of the ordinary tensor product. The dependence on each effect is linear in its single-site row by conditioning on the remaining effects first. We refer to $\pi_n z$ as the table. One can use a basis of local effects in each slot. The projection $i_n\pi_n$ need not be positive.

Local tomography means separation by product measurements on every composite. On $n$ sites the elementary product tests separate exactly when $d_n=m^n$. If this holds at all widths, it holds on any given list of types. Append fixed independent states on their complements, use elementary tests on the larger powers and absorb the complements into local tests. Discarding the complements recovers the original input.

\subsection{The controlled widths}
An exchange through width $N$ is an indexed family of actual two-port channels with the following properties. Its placements $P_j(t)$ on the first two of $j$ sites, $2\le j\le N$, are continuous on the full state spans, $0\le t\le 1$. They start at identity and end at the structural transposition $S_{12}^{[j]}$ on each such span. We require that $P_N(t)$ map the normalized base onto itself at each time. For example, suppose that for every $s\le t$ a common two-port channel propagates $P_j(s)$ to $P_j(t)$ on this list. In this case the remaining propagator followed by structural exchange is a left inverse at every listed width. It is also a right inverse by finite dimension. Thus the stated condition holds. A common reversible path on all finite extensions is a special case. No differentiability is required.

In general surjectivity on the spanning base gives invertibility of the linear map. Even without physical propagators, the inverse of $P_N(t)$ is a limit of positive powers by compactness of the base automorphism group. Independent insertion intertwines every smaller placement with this one. The invariant subspaces supplied by insertion are invariant also under the inverse, so the same sequence of powers supplies the inverse tuple on all listed widths. We will only use these inverse tuples in closure.

Our condition on the isolated pair is
\begin{equation}\label{eq:aut}
 \pi_2 z=\pi_2 z' \quad\Longrightarrow\quad
 \pi_2 P_2(t) z=\pi_2 P_2(t) z' \quad(z,z'\in\Omega_{A^2},\ 0\le t\le1).
\end{equation}
Each vector in $\ker\pi_2$ is a multiple of a state difference, by generation and zero mass. Thus \eqref{eq:aut} is equivalent to invariance of that kernel and gives a continuous quotient path
\begin{equation}\label{eq:quot}
 \pi_2 P_2(t)=B(t)\pi_2,\qquad B(t)=\pi_2 P_2(t)i_2 .
\end{equation}
It acts by automorphisms of the compact spanning set $\pi_2\Omega_{A^2}$ and ends in the ordinary flip. In particular $B(t)$ can be obtained from independent inputs once \eqref{eq:aut} is known. Such inputs alone do not test \eqref{eq:aut}. We have not asserted $P_2(t)i_2=i_2B(t)$.

\subsection{Angular length}
For an element $U$ of a compact real matrix group let $a(U)$ be the largest absolute principal argument of its eigenvalues. For a continuous path $P$ in the group put
\begin{equation}\label{eq:length}
 L(P)=\sup_{0=t_0<\cdots<t_l=1}
       \sum_{j=1}^l a\big(P(t_j)P(t_{j-1})^{-1}\big),\qquad
 L_n=L(P_n),\quad L_{\rm vis}=L(B).
\end{equation}
An automorphism group of a compact spanning base is compact. Indeed the images of a basis bound all the maps and their inverses, and both directions of preservation pass to limits. For the paths here the normalization coordinate contributes just an eigenvalue one on the quotient by differences, so including it does not change the angles. We use the same notation on subintervals.

\begin{theorem}[An additional half turn]\label{th:main}
Suppose an exchange through width $N$ satisfies \eqref{eq:aut}. If the least $k$ with $d_k>m^k$ satisfies $k+2\le N$, then
\begin{equation}\label{eq:gap}
          L_N\ge L_n\ge L_{\rm vis}+\pi\ge 2\pi
                         \qquad(k+1\le n\le N).
\end{equation}
Thus $L_N<L_{\rm vis}+\pi$ implies $d_j=m^j$ for $1\le j\le N-2$. If such exchanges exist for arbitrarily large $N$, local tomography holds. The selected exchanges may differ with $N$. For one exchange valid at every width the lower bound holds at every $n\ge k+1$ if there is a first failure $k$.
\end{theorem}

Write $C_n$ for the state cone on $n$ sites. Its table cone is $\mathcal T_n=\pi_n(C_n)$. An event $T$ between powers with $a$ input sites and $b$ output sites \emph{acts on tables} if $\pi_b T=\bar T\pi_a$ for some linear $\bar T$. The trivial power has table space $\R$. A test acts on tables if every branch does. On powers, all statements about table instruments concern these induced maps, leaving hidden coordinates unspecified.

\begin{theorem}[Quantum reconstruction]\label{th:quant}
Consider exchanges satisfying \eqref{eq:aut}.
\begin{enumerate}
\item One exchange through three sites with $L_{\rm vis}<2\pi$ gives coordinates $V=\Herm_r(\C)$, $m=r^2$, $r\ge2$, in which every $\mathcal T_n$ is the positive semidefinite cone on $(\C^r)^{\otimes n}$ with trace as mass. Events acting on tables induce completely positive maps. Every finite quantum instrument between powers can be approximated on the tables, with its specified weights, by actual tests acting on tables.
\item If exchanges through arbitrarily large $N$ satisfy $L_N<2\pi$, all system types have compatible complex matrix state spaces. All events are completely positive, the closed cones of rescaled events are the completely positive cones, and every finite quantum instrument belongs to operational closure with its specified probabilities.
\end{enumerate}
Conversely the full complex theory on the given types admits a common exchange of length $\pi$.
\end{theorem}

In both parts a single sequence of actual tests approximates the whole list of branches on every fixed finite extension, on tables of powers in part 1 and on full states in part 2. We use ordinary linear map convergence in these finite-dimensional spaces. In particular the second assertion controls correlations with a reference. Section~\ref{sec:exact} addresses exact implementation.

For example, one qualifying exchange through eight sites with $L_8<2\pi$ gives the quantum table cones at all sizes and separation through six sites. The examples of Section~\ref{sec:sharp} show why the table conclusion alone cannot imply separation. At least one additional site is needed in general. Whether two can always be reduced to one in the finite test is open here.

\paragraph{Proof strategy.}
A two-site action on product probabilities yields one-site generators by inserting and testing an extra site. At one width less we combine these local generators with the original action. The flip groups the resulting interactions into full matrix blocks. Positivity bounds their representations on registers with spectators. On a subspace containing inputs with a fresh site, the exchange splits as a tensor product. The structural exchange moves a hidden difference out of the space of independent insertions, forcing an extra rotation on the second tensor factor. For instrument probabilities we apply the algebra argument a second time to normalized channels.

\subsection{Two elementary facts about length}
\begin{lemma}\label{lem:length}
Length is additive under concatenation. It cannot increase on invariant subspaces or quotients, and for paths in compact real matrix groups
\[
                    L(P\otimes R)=L(P)+L(R).
\]
The lengths $L_j$ are nondecreasing with width and $L_2\ge L_{\rm vis}\ge\pi$.
\end{lemma}
\begin{proof}
Average an inner product over the group. In the resulting orthogonal coordinates $a(U)$ is the largest spherical distance from a unit vector to its image, by the real block decomposition. The triangle inequality proves monotonicity of partition sums under refinement and hence concatenation. Restriction and quotient arguments use inclusion of spectra. For tensor products, refine until both angles on each increment have sum less than $\pi$, using uniform continuity. The eigenvalues multiply, and conjugate eigenvalues occur together, so one can add the two largest angles with the same sign. A common refinement approximating both suprema proves additivity, also for infinite length. Inserting an independent state on an idle site intertwines the smaller path with the larger one, and \eqref{eq:quot} gives the table quotient. Finally the flip on $V\otimes V$ has eigenvalue $-1$ since $m>1$.
\end{proof}

For a differentiable path with continuous derivative the length is the integral of the spectral radius of $\dot P P^{-1}$. In invariant orthogonal coordinates this generator is skew and its norm is the spectral radius. Integration of speeds bounds the partition sums from above. Conversely the angle dominates the operator norm of the chord, whose sums on fine partitions converge to the integrated speed. In particular a one-parameter group has length equal to duration times the largest absolute frequency.

\paragraph{A single delay for a fixed generator.}
Suppose a spanning family of pair preparations is known. From its vectors $z$ select a basis $h_1,\ldots,h_e$ of $\ker\pi_2$ among $z-i_2\pi_2 z$, where $e=d_2-m^2$. For an interior normalized state $w$, all $w\pm\epsilon h_l$ are states for sufficiently small $\epsilon>0$. Testing \eqref{eq:aut} on these $e$ pairs suffices by linearity.

If $P_2(t)=\exp(tG)$ on $[0,1]$, one irrational delay $\tau\in(0,1)$ suffices. The kernel is invariant at time one by structural exchange. Invariance at $\tau$ thus implies invariance at every integer combination of $1,\tau$, using the mathematical inverses on this finite-dimensional space. These times are dense, proving the assertion. Compare the two-delay argument in \cite{qr12}. If $L_2<2\pi$ is known independently, any interior delay works. The identity $\exp(2G)=I$ and the length bound leave only eigenvalues $0,\pm i\pi$ for the diagonalizable $G$. Their exponentials at the chosen delay are distinct, so interpolation recovers $G$ from the sampled matrix. These are exact statements. They provide neither a length estimate nor an error tolerance from finite samples.

\section{Two ports acting on a table}\label{sec:slice}
Throughout Sections~\ref{sec:slice} and~\ref{sec:gap} fix an exchange through width $N$ satisfying \eqref{eq:aut}. We impose no upper bound on its length.
\subsection{Finite lists of placements}

For $b=1,2$ and $q\ge b$ represent a physical event from $b$ sites to $b$ sites by its tuple of actions at all widths $b,\ldots,q$. Let $\mathcal C_{b,q}$ be the closure of nonnegative multiples of these tuples, with the same multiplier at each width. It is a convex multiplicative cone, by randomization, coarse graining and composition. Take invertible tuples in it whose inverses are also in it. For $b=2$ impose in addition that the isolated component preserves $\ker\pi_2$. Write $G_{b,q}$ for the resulting group. Each is closed relative to a finite product of general linear groups, hence a Lie group. We use standard finite-dimensional Lie theory as in \cite{knapp40,fh15}.

The visible projection on $G_{1,q}$ is the isolated action on $V$. On $G_{2,q}$ it is the induced action on $V\otimes V$. Write $\mathfrak g_q$ and $\mathfrak l_q$ for the respective images of the Lie algebras. These are real matrix Lie algebras containing the scalar matrices. We only take images at the Lie algebra level here. There is no need to suppose the projected groups are closed.

\begin{lemma}[Kernels and slices]\label{lem:slice}
The kernels of the two group projections are compact. The one-site algebras decrease with $q$, and
\begin{equation}\label{eq:slice}
 \mathfrak g_q\otimes I+I\otimes\mathfrak g_q
     \ \subseteq\ \mathfrak l_q
     \ \subseteq\ \mathfrak g_{q-1}\otimes\mathfrak g_{q-1}.
\end{equation}
For $q\le N$ the group generated by $\exp\mathfrak l_q$ contains the flip.
\end{lemma}
\begin{proof}
For a tuple $T$ on two sites with visible action $B_T$ and any retained width $j$, causality gives
\begin{equation}\label{eq:mass}
 u_{A^j}T_j=u_{A^2}T_2\Delta_{12}
          =(u_A\otimes u_A)B_T\pi_2\Delta_{12},
\end{equation}
where $\Delta_{12}$ discards the spectators. The first equality holds for rescaled physical events and passes to limits. The second uses preservation of the kernel only for the limiting tuple. The corresponding one-site identity is immediate. A tuple projecting to identity therefore preserves all masses, as does its inverse. Compactness follows from the compact base automorphism groups.

Restriction gives the descending chain. A one-site event on a pair acts on the table by its isolated action in that slot. This follows by conditioning on the effect at the other slot. Placement of one-site tuples therefore gives the first inclusion of \eqref{eq:slice}.

For the second take a generator $\widehat X$ at two sites with projected generator $X$. Insert a normalized interior state $p$ on port two and condition on a nonzero physical effect $f$ there. At width $j$ call these operations $J_{p,j}$ and $C_{f,j}$, with $j$ counting the sites before insertion. For either sign of $t$ use the tuple
\[
 \left(\frac{C_{f,j}\exp(t\widehat X_{j+1}/a)J_{p,j}}{f(p)}\right)^a
                        \qquad (1\le j\le q-1)
\]
as the positive integer $a$ tends to infinity. The factor in parentheses is identity at zero. The tuple lies in the one-site cone, and the limit is an exponential with inverse obtained by changing the sign. At $j=1$, $C_{f,1}=(I\otimes f)\pi_2$ and $J_{p,1}v=i_2(v\otimes p)$. Thus $(I\otimes f)X(\cdot\otimes p)$ lies in $\mathfrak g_{q-1}$. The input vectors and effects used in these slices span. Interchanging slots and intersecting the two resulting tensor subspaces gives the second inclusion. The calculation does not require the two-site event to take independent inputs into their linear span.

Finally the exchange path is in the identity component of $G_{2,q}$ by the simultaneous inverse limits on this list and \eqref{eq:aut}. A connected Lie group is generated by exponentials. Project the endpoint.
\end{proof}

\subsection{Completing the algebra on two adjacent widths}\label{sec:match}

Slicing a two-site action costs one site. At the reduced width we can place the resulting local actions beside the two-site action. Their commutators may enlarge the algebra. The next lemma keeps the original algebra and the enlarged one separate. All Lie algebras in it are complex and finite dimensional. Tensor products in inclusions denote vector spaces of matrices.

\begin{lemma}[Interaction components]\label{lem:graph}
Let $\dim E>1$. Let matrix Lie algebras $\mathfrak b$ on $E$ and $\mathfrak a$ on $E\otimes E$ contain scalars. Suppose
\[
 \mathfrak a\subseteq\mathfrak b\otimes\mathfrak b,\qquad
 \mathrm{flip}\in\langle\exp\mathfrak a\rangle.
\]
Let $\mathfrak c$ be generated as a Lie algebra by $\mathfrak a$ and both local copies of $\mathfrak b$. Then $\mathfrak b$ is irreducible and reductive. There is a decomposition $E=\bigotimes_\alpha F_\alpha$, with $\dim F_\alpha\ge2$, such that
\begin{equation}\label{eq:components}
 \begin{split}
 \mathfrak c&=\C I\oplus\bigoplus_\alpha\mathfrak{sl}(F_\alpha\otimes F_\alpha),\\
 \mathfrak b&\subseteq\mathfrak d:=\{Z:Z\otimes I\in\mathfrak c\}
               =\C I\oplus\bigoplus_\alpha\mathfrak{sl}(F_\alpha).
 \end{split}
\end{equation}
The summands act with identities on the remaining factors. Each $F_\alpha$ carries at least one nontrivial simple ideal of $[\mathfrak b,\mathfrak b]$ supported on that factor alone.
\end{lemma}
\begin{proof}
A nonzero proper $\mathfrak b$-invariant subspace $U$ would make $U\otimes E$ invariant under the flip. Thus $\mathfrak b$ acts irreducibly. Lie's theorem gives a common eigenvector for its radical. The weight is fixed by the connected group generated by $\mathfrak b$, since conjugation permutes only finitely many weights. The common eigenspace is therefore all of $E$. The radical consists of scalars. Decompose
\[
  \mathfrak b=\C I\oplus\bigoplus_i\mathfrak s_i,\qquad E=\bigotimes_i E_i
\]
into simple ideals and their nontrivial irreducible representations.

\emph{Edges.} Use two copies of the index set, left and right. Join $i$ on the left to $j$ on the right if projection of $\mathfrak a$ on $\mathfrak s_i\otimes\mathfrak s_j$ is nonzero. Under the two independent local adjoint actions the mixed modules in $\mathfrak b\otimes\mathfrak b$ are irreducible, mutually inequivalent and distinct from the scalar and local modules. Even isomorphic simple ideals act in different slots. The submodule generated by $\mathfrak a$ under the local actions stays in $\mathfrak b\otimes\mathfrak b$ and lies in $\mathfrak c$. By complete reducibility it contains each indicated mixed module in full.

\emph{One edge.} Write $\mathfrak s=\mathfrak s_i$ and $\mathfrak t=\mathfrak s_j$. For $Y\in\mathfrak t$ use
\[
 [X\otimes Y,X'\otimes Y^a]=[X,X']\otimes Y^{a+1}.
\]
Since $[\mathfrak s,\mathfrak s]=\mathfrak s$, we obtain $\mathfrak s\otimes Y^a$ for every $a\ge0$, starting with the local and mixed terms. The positive powers alone span $\operatorname{End}(E_j)$. Indeed polarization gives symmetrized words. Interchanging adjacent letters changes a word by a nonempty shorter word involving their bracket. Induction gives every nonempty word. These span a nonzero two-sided ideal of the unital associative algebra generated by $\mathfrak t$, which is the full matrix algebra by Burnside's theorem \cite{burnside41}.

We now have $\mathfrak s\otimes\mathfrak{sl}(E_j)$. Using $[\mathfrak{sl}(E_j),\mathfrak{sl}(E_j)]=\mathfrak{sl}(E_j)$, repeat the positive powers argument in the other slot. This gives $\operatorname{End}(E_i)\otimes\mathfrak{sl}(E_j)$. Starting instead at the other end gives $\mathfrak{sl}(E_i)\otimes\operatorname{End}(E_j)$. Their sum is $\mathfrak{sl}(E_i\otimes E_j)$.

\emph{Components.} Along a spanning tree, suppose we have all traceless matrices on a block and attach a new vertex by an edge. The edge supplies the full local algebra at the new vertex and a nonzero mixed tensor of traceless matrices on the block and vertex. The independent adjoint actions generate that entire mixed module, giving all traceless matrices on the enlarged block. Conversely every original generator is a sum of terms supported within components, so distinct components cannot couple.

Each exponential word acts separately on the components. Its conjugation preserves the full associative matrix algebra on each component, including any isolated vertex. The flip takes the matrix algebra of each left vertex to that of its right copy. These two vertices must belong to the same component, since the algebras of different components intersect only in scalars. This excludes isolated vertices. Each component has the same index subset on both sides. Tensor the $E_i$ in that subset to form $F_\alpha$. This proves the first equality in \eqref{eq:components}. Taking the normalized partial trace over the right port puts $\mathfrak d$ in the stated sum, and the reverse inclusion follows from the full block actions.
\end{proof}

\begin{lemma}[Two widths]\label{lem:cut}
Let $N\ge3$ and set $q=N-1$. Take $\mathfrak b=\mathfrak g_q$, $\mathfrak a=\mathfrak l_N$ and define $\mathfrak c,\mathfrak d$ as above over $\R$. Then
\begin{equation}\label{eq:widths}
 \mathfrak l_N\subseteq\mathfrak c\subseteq\mathfrak l_q,
 \qquad
 \mathfrak g_q=\mathfrak b\subseteq\mathfrak d\subseteq\mathfrak g_{q-1}.
\end{equation}
The complexifications satisfy \eqref{eq:components}. The representation of $\mathfrak b$ on $V$ is absolutely irreducible, and its derived algebra has no compact simple ideal.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:slice} at $N$. Restriction places $\mathfrak l_N$ in $\mathfrak l_q$, which contains both local copies of $\mathfrak g_q$. Thus it contains $\mathfrak c$. At $q$ the slice inclusion puts $\mathfrak c$ inside $\mathfrak g_{q-1}\otimes\mathfrak g_{q-1}$. Applying a functional with value one on the second identity to $Z\otimes I$ proves the final inclusion. Generation by brackets and the defining linear condition for $\mathfrak d$ commute with complexification. Apply Lemma~\ref{lem:graph} to $V_{\C}$.

A compact simple ideal of $[\mathfrak b,\mathfrak b]$ would integrate to an action of its simply connected compact group preserving the site cone, since $\mathfrak b=\mathfrak g_q$. Averaging an interior vector gives a nonzero fixed vector. The space killed by the ideal is $\mathfrak b$-invariant, hence all of $V$, contradicting faithfulness.
\end{proof}

\begin{proposition}[The visible representation]\label{prop:real}
With the notation of Lemma~\ref{lem:cut}, one has linear coordinates
\begin{equation}\label{eq:real}
 \begin{split}
 V&=\bigotimes_{\nu=1}^s\Herm_{r_\nu}(\C),\qquad m=\prod_\nu r_\nu^2,\quad r_\nu\ge2,\\
 \mathfrak d&=\R I\oplus\bigoplus_\nu\mathfrak{sl}_{r_\nu}(\C)_\R,\qquad
 \mathfrak c=\R I\oplus\bigoplus_\nu\mathfrak{sl}_{r_\nu^2}(\C)_\R .
 \end{split}
\end{equation}
The real Lie algebra actions are infinitesimal congruences $x\mapsto Hx+xH^*$. Each pair action is in the tensor coordinates of the two corresponding sites. Moreover $L_{\rm vis}\ge s\pi$.
\end{proposition}
\begin{proof}
The real structure on $V_{\C}$ permutes the simple ideals of the derived algebra of $\mathfrak d_{\C}$ in \eqref{eq:components}. It cannot fix one of them. If it did, conjugation on endomorphisms would preserve the full associative factor generated by that ideal. On this matrix algebra the induced antilinear involution is implemented by an antilinear $J$ with $J^2=\pm I$ after scaling. Indeed composing with ordinary conjugation gives an inner automorphism, and $J^2$ is scalar by commutation, real because it commutes with $J$.

In the real case a basis of fixed vectors gives a subgroup $\mathrm{SO}(\dim F_\alpha)$ on that factor. In the other case use a basis of pairs $v,Jv$ to obtain the compact symplectic group. These connected compact groups are generated by exponentials of the corresponding real traceless algebra in $\mathfrak d$ and preserve the site cone by \eqref{eq:widths}. Neither has a fixed vector in the defining space, hence neither has one in the full tensor. Averaging an interior vector would therefore give zero, impossible for a proper cone.

The ideals occur in conjugate pairs. Identify the second defining space in each pair with the conjugate of the first via the induced equivalence of their associative matrix algebras. The standard real form on $F_\alpha\otimes\overline{F_\alpha}$ is the Hermitian space with the displayed action. The tensor product of these real structures and the original one differ by a complex scalar by irreducibility. This scalar has modulus one and is removed by a scalar change of coordinates. On two slots the same identifications work because the two local associative algebras generate the paired matrix algebra. This proves \eqref{eq:real} as a statement about linear spaces and actions. We have not yet identified the state cones in these coordinates.

Each $B(t)$ is a product of exponentials from $\mathfrak l_N\subseteq\mathfrak c$ by connectedness of the exchange tuple. It is thus a positive scalar times a tensor of determinant-one congruences. Its real determinant is one by connectedness and preservation of a compact spanning base. Hence the positive scalar is one. The tensor factors as real maps are unique, since they preserve the ordinary positive matrix cones and have determinant one. The group generated by $B(t)$ is relatively compact. In Euclidean tensor norms the operator norms multiply and each factor and its inverse have norm at least one. Consequently the factor groups are bounded with bounded inverses. Limits are still determinant-one congruences, as bounded congruences bound the norms of the implementing matrices squared. Compactness and uniqueness give continuous paths of factors. At the endpoint each is the flip of two identical Hermitian spaces and has eigenvalue $-1$. Apply Lemma~\ref{lem:length}.
\end{proof}

\section{How a hidden difference forces an extra rotation}\label{sec:gap}

It suffices to find one invariant subspace of the larger register on which both rotations are present. We obtain it from the last site, independently supplied. We do not need to decompose the entire state cone.

\subsection{Lifting the simple algebras}
Set $q=N-1$ as in Lemma~\ref{lem:cut}. In the Lie algebras of $G_{1,q}$ and $G_{2,q}$ take the inverse images of $[\mathfrak b,\mathfrak b]$ and $[\mathfrak c,\mathfrak c]$, respectively. Both targets are semisimple without compact simple factors by Lemma~\ref{lem:cut} and \eqref{eq:real}. Each has a unique Lie algebra section, centralized by the entire kernel of the original group projection. A section is a homomorphism to the tuple algebra projecting back to the given matrices.

To see existence, take the inverse image of that semisimple part and a Levi subalgebra. The radical has zero image, and the simple summands in the Levi subalgebra with nonzero image give a section. The kernel algebra is compact by Lemma~\ref{lem:slice}. The section acts trivially by derivations on its semisimple part, since the derivations there are inner and a noncompact simple summand admits no nonzero map into a compact Lie algebra. On the central torus of the connected kernel the conjugations act trivially since torus automorphisms form a discrete group. Thus the section commutes with the kernel algebra. The difference of any second section and the first is now a homomorphism into the compact kernel algebra, hence zero. This argument applies also to the two local copies of $[\mathfrak b,\mathfrak b]$ inside $[\mathfrak c,\mathfrak c]$. Conjugation by any element of the group kernel gives another section and thus fixes the first one, even for a disconnected kernel.

In particular placing the single-site sections on the pair agrees with restricting the pair section to the corresponding local algebras. Both project to exactly the same actions on the table. This comparison uses only $\mathfrak b$ at width $q$. The larger $\mathfrak d$ was used on one site at width $q-1$ to identify the real form. We do not place its one-site lifts at width $q$. On an independent product the action of a placed local tuple agrees with its action on the active block tensored with identity on the independent block. This holds for true events, then for the rescaled tuple limits by continuity, and for their generators by differentiation.

\subsection{The representation containing a fresh site}
Let $A_1,A_2$ denote the active pair and let $R$ be any other list of $j-2$ sites with $2\le j\le q$. Inside $V_j$ consider the subspace
\begin{equation}\label{eq:X}
             X=V_{A_1R}\boxtimes V_{A_2}.
\end{equation}
This denotes the linear span of the indicated independent products, canonically isomorphic to the tensor product by separation on the two blocks. In particular $A_2$ is fresh. The subspace is invariant under the two separate lifts of $[\mathfrak b,\mathfrak b]$. It need not be invariant under the actual exchange.

\begin{lemma}[An invariant subspace containing $X$]\label{lem:fresh}
There is a real subspace $W\subseteq V_j$ containing $X$ and coordinates
\[
             W=(V\otimes V)\otimes M,\qquad
             X=(V\otimes V)\otimes M_0,\quad M_0\subseteq M ,
\]
such that on $W$ the exchange has the form
\begin{equation}\label{eq:factor}
                        P_j(t)|_W=B(t)\otimes R_j(t).
\end{equation}
The maps $R_j(t)$ form a continuous path starting at identity in a compact real matrix group.
\end{lemma}
\begin{proof}
Fix a factor $\nu$ of \eqref{eq:real} and put $d=r_\nu^2\ge4$. For a real traceless diagonal matrix $D$ of order $d$, write $\widehat D$ for the lift of the corresponding pair congruence generator. In any fixed norm
\begin{equation}\label{eq:growth}
 \left\|\exp(t\widehat D_j)\right\|
       \le C_{j,D}\exp(2t\max_i D_{ii}) \qquad(t\ge0).
\end{equation}
Indeed the growth rate on the table follows from the entries of the congruence. Equation~\eqref{eq:mass} bounds the mass on each normalized input by the same rate. Positive output vectors have norm bounded by a fixed multiple of their mass. Apply this to a basis of normalized inputs. This step uses the quotient action even when the isolated pair has hidden directions.

Complexifying the real pair algebra for this factor gives two copies of $\mathfrak{sl}_d(\C)$. Take an irreducible summand with highest weights of Dynkin labels $\lambda_i,\mu_i$. In defining and conjugate defining coordinates the real matrix $D=\operatorname{diag}(1,\ldots,1,1-d)$ occurs in both copies. The $i$th fundamental weight takes the value $i$ on $D$, as seen on the $i$th exterior power. Applying \eqref{eq:growth} to a highest-weight vector gives
\begin{equation}\label{eq:degree}
                    \sum_{i=1}^{d-1} i(\lambda_i+\mu_i)\le 2 .
\end{equation}
The only type nontrivial on both copies is therefore the defining representation on each. This is the complexification of $\Herm_d(\C)$ with its congruence action.

In the complexification of $X$ the local algebra at $A_2$ acts on the independently supplied site in its visible representation. For every $\nu$, both complex simple ideals of the pair in \eqref{eq:real} contain, each in its own block, a nonzero simple ideal of the fresh site's complexified $[\mathfrak b,\mathfrak b]$. Indeed each component in Lemma~\ref{lem:graph} contains a vertex on the second port. Project $X_{\C}$ onto any irreducible summand of the lifted pair algebra in $(V_j)_{\C}$ along invariant summands. This intertwines the local actions. If the pair summand is trivial on either complex copy, the projection vanishes because of the fresh-site ideal in that copy. In detail, each such ideal $\mathfrak a$ satisfies $\mathfrak a X_{\C}=X_{\C}$ (linear span), so every intertwiner into a trivial $\mathfrak a$-module vanishes. By \eqref{eq:degree}, $X_{\C}$ lies in the sum of copies of the standard two-sided type for every $\nu$.

This sum is defined over $\R$, since the type has the real form $V\otimes V$ and the sum of all its copies is canonical. Call the resulting real space $W$. Taking $M$ to be the real space of intertwiners from $V\otimes V$ to $W$ gives the asserted evaluation isomorphism. Indeed the intertwining equations complexify, and evaluation is an isomorphism over $\C$ by Schur's lemma. The restriction of the standard pair type to the two copies of $[\mathfrak b,\mathfrak b]$ is absolutely irreducible, since it is the external tensor product of two absolutely irreducible site representations. Thus their invariant subspace $X$ has the displayed form for a real multiplicity subspace $M_0$.

For each $t$ express $B(t)$ by exponentials from $\mathfrak c$ and lift their product at width $q$, taking scalar generators to ordinary scalar generators. On $W$ this gives $B(t)\otimes I$. Dividing the actual tuple by the lift leaves an element of the compact kernel. It centralizes the lifted pair algebra, hence preserves $W$ and acts on it as $I\otimes R_j(t)$. These multiplicity actions belong to a compact group by continuity of the kernel representation. Equation~\eqref{eq:factor} gives continuity in $t$ directly, regardless of the choice of exponential words.
\end{proof}

\subsection{A difference invisible to every last-site outcome}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Since $k+1\le q=N-1$, use Lemma~\ref{lem:fresh} at $j=k+1$. Let $0\ne x\in\ker\pi_k$ on $A_1R$, and insert a normalized state $p$ at $A_2$. For every physical effect on $A_1$ the conditional vector of $x$ on $R$ has all product statistics zero. By minimality of $k$ it is zero. This is a linear statement about a difference, with no normalization of the conditional vector.

Put $y=x\boxtimes p\in X$. The vector $S_{12}^{[j]}y$ is nonzero, but conditioning it on \emph{any} effect on $A_2$ now gives zero. Such a vector cannot belong to $X$, since the effect rows span $V^*$ and separate the last tensor slot there. Thus the structural transposition fails to preserve $X$. The flip of the visible slots preserves $X$ in the coordinates of Lemma~\ref{lem:fresh}. Consequently $R_j(1)\ne I$. It squares to identity by \eqref{eq:factor}, so it has eigenvalue $-1$. Lemma~\ref{lem:length} yields
\[
 L_{k+1}\ge L(P_{k+1}|_W)=L_{\rm vis}+L(R_{k+1})\ge L_{\rm vis}+\pi .
\]
Monotonicity gives the other widths. For a common path we can choose the cutoff as large as needed and retain the bound at $k+1$.
\end{proof}

The argument uses no signs or positivity properties of $x$. In particular it does not require a pure independent input on any register. The role of the fresh port is twofold. It selects the two-sided representation in \eqref{eq:degree} and makes the hidden difference detectable as a failure of invariance of \eqref{eq:X}.

\section{Quantum tables and quantum instruments}\label{sec:quant}

\begin{proof}[Proof of Theorem~\ref{th:quant}]
We first prove part 1. We keep any hidden directions throughout this part.

\paragraph{Passing to the tables at every width.}
The image of the normalized base under $\pi_n$ is compact and has mass one. Its cone $\mathcal T_n$ is therefore closed. It spans by \eqref{eq:table} and is pointed by strict positivity of mass. For an event acting on tables, its placement beside $h$ idle sites satisfies
\begin{equation}\label{eq:extended}
 \pi_{b+h}T^{[a+h]}=(\bar T\otimes I_{V^{\otimes h}})\pi_{a+h}.
\end{equation}
Indeed condition first on product effects at the idle sites, then use the isolated identity. The same conclusion holds in the limit in the following precise sense. Let $\lambda_i T_i$ be rescaled events converging on the isolated input to a map $F$ with $\pi_b F=\bar F\pi_a$. For each fixed input on $a+h$ sites the output tables of the rescaled placements converge to the right hand side of \eqref{eq:extended} with $\bar F$. Test against a basis of product rows and use the same conditioning argument. The $T_i$ need not themselves act on tables. We conclude that $\bar F\otimes I$ preserves the table cones without assuming convergence of the full placements.

\paragraph{Identifying the cones.}
Use $N=3$ and $q=2$ in Proposition~\ref{prop:real}. Since $L_{\rm vis}<2\pi$, there is just one factor. The site space is $\Herm_r(\C)$ and the pair table space is $\Herm_{r^2}(\C)$ under the ordinary Hermitian tensor identification. By \eqref{eq:widths} the algebras $\mathfrak d$ and $\mathfrak c$ lie in $\mathfrak g_1$ and $\mathfrak l_2$, respectively. Lift each generator to the corresponding tuple algebra and exponentiate with either sign. These exponentials are limits of rescaled events on the active sites. The preceding paragraph gives invariance of the table cones under placements of all special linear congruences on sites and pairs, including their inverses.

Here is the generation argument on successive powers. Suppose two blocks already have the special linear congruences and two boundary sites, one from each block, can be coupled by their full pair group. At the level of matrix generators there are the two local traceless algebras and a nonzero interaction in the tensor of traceless matrices. The latter is obtained by extending a traceless tensor on the boundary pair by identities. Both its real and imaginary multiples are present. Under the two independent adjoint actions its complex span is the whole mixed tensor by simplicity. This gives the entire traceless matrix algebra on the combined block. The same argument for special unitaries uses traceless Hermitian Hamiltonians as real modules, whose complexifications are irreducible. This is the form of universality needed below, related to Hamiltonian simulation \cite{dodd90}. Induction gives all special linear congruences on every power.

Large diagonal congruences and positive rescaling give the projection $x\mapsto x_{11}E_{11}$ in the limit on one site. Take diagonal entries $e^{(r-1)t},e^{-t},\ldots,e^{-t}$ and divide the map by $e^{2(r-1)t}$. Since the cone spans, one of the two signs of $E_{11}$ is in it. Choose the overall sign of coordinates to make this the positive one. Unitary rotations give all positive rank-one rays. A negative quadratic value on any state would then give the negative of such a ray by rotating and projecting, contradicting pointedness. Thus the cone is precisely the positive matrix cone. Strict positivity of the deterministic row permits a congruence change making it the trace. Use tensor powers of this change, which normalize the full congruence groups. On every power an independent product already supplies a positive rank-one ray. The same rotation and projection argument gives exactly the positive matrix cone there.

\paragraph{Recovering normalized controls.}
By testing with a copy of the input, every map induced by an event acting on tables is completely positive by \eqref{eq:extended}. The quotient exchange $B(t)$ has a completely positive inverse by recurrence of its powers. It is thus a unitary conjugation. Indeed the Kraus products for the composite with the inverse are all scalar multiples of identity. One is nonzero, and fixing the corresponding invertible inverse Kraus matrix makes all original Kraus matrices proportional. Trace preservation finishes the argument.

For $j=1,2$ let $K_j$ be the unitaries whose conjugations belong to the closure of the maps induced by actual channels acting on $j$-site tables. In the rest of this paragraph channel closure refers to these maps. The $K_j$ are compact groups containing all phases. Closedness and composition are immediate, and recurrence of positive powers supplies inverses. Write $\mathfrak b_j$ for the complexified Lie algebras on the corresponding \emph{Hilbert spaces}. We claim
\begin{equation}\label{eq:second}
 \mathfrak b_1\otimes I+I\otimes\mathfrak b_1
        \subseteq\mathfrak b_2\subseteq\mathfrak b_1\otimes\mathfrak b_1 .
\end{equation}
Independent placement gives the first inclusion. For $-iH\in\operatorname{Lie}K_2$, supply a state $\rho$ at slot two, apply conjugation by $\exp(-itH/a)$ and discard that slot. The reduced channel equals
\[
 I-\frac{it}{a}[H_\rho,\cdot]+O(a^{-2}),\qquad
 H_\rho=\Tr_2[(I\otimes\rho)H].
\]
Its $a$th power converges to conjugation by $\exp(-itH_\rho)$. Each approximant can be chosen to act on tables and both the preparation and discard do so by \eqref{eq:extended}. Every finite power therefore belongs to channel closure, and this holds for both signs of $t$. Therefore $-iH_\rho\in\operatorname{Lie}K_1$. Slice on both sides and use that density matrices span after complexification. This proves \eqref{eq:second}.

The table path $B(t)$ gives a path of projective unitaries in the image of $K_2$. It lifts to $K_2$ starting at identity by local sections, ending in the Hilbert swap up to a phase. Since the phase circle is included, the swap is in the connected group. Apply Lemma~\ref{lem:graph} to $\mathfrak b=\mathfrak b_1$ and $\mathfrak a=\mathfrak b_2$ in \eqref{eq:second}. Here $\mathfrak c=\mathfrak b_2$ and $\mathfrak d=\mathfrak b_1$, the latter by slicing the second identity. Conjugation for the compact real form preserves each simple ideal. Exchanging two ideals would give a noncompact complex simple algebra viewed as real inside a compact algebra. The tensor decomposition of the single-site Hilbert space can be chosen unitary. Indeed the compact real algebra on each simple factor preserves a positive Hermitian form by averaging over its simply connected compact group. The product form agrees with the given form up to scale by irreducibility. The real dimensions then give the full special unitary algebra on each matched pair of factors.

Up to phases the pair path therefore splits into unitary paths on the matched factors. These projective factors vary continuously since the tensor map from the product of their projective unitary groups is an injection from a compact space. Each ends in the corresponding swap. Their conjugations on Hermitian spaces impose a length of at least $\pi$ each by Lemma~\ref{lem:length}. Here $L_{\rm vis}<2\pi$, so there is only one factor. We conclude that $K_2$ contains every unitary. The unitary generation argument above puts all unitary conjugations in channel closure at every width. The second application of the length bound was needed because a full group of rescaled filters alone gives no lower bound on success probabilities.

\paragraph{Instruments without an ideal detector.}
On tables the allowed single-site binary effects include a nonscalar effect by separation. Choose two orthogonal eigenvectors with distinct probabilities $p_0<p_1$. Use them to encode each bit of a finite outcome label $j$ in $h$ repeated copies, writing $f_j^{(h)}$ for the resulting unit vector. Measure the binary effect independently, classifying each bit by the midpoint of $p_0,p_1$. The error per bit is at most $1/[h(p_1-p_0)^2]$ by the variance bound. Assign unused labels to an arbitrary valid outcome. This is a repetition scheme for noisy measurements, related to \cite{noisy}.

Given Kraus matrices $A_{jl}$ for the desired instrument, use the isometry
\[
   \xi\longmapsto\sum_{j,l} A_{jl}\xi\otimes f_j^{(h)}\otimes |j,l\rangle .
\]
Here the last vectors are orthonormal in an additional register. Discarding that register removes all cross terms, so the resulting maps after readout are exactly a classical mixing of the target branches. The mixing matrix tends to identity. Pad to equal powers with pure table inputs and spare outputs and extend the isometry on the input subspace to a unitary. Such table inputs are available by the definition of $\mathcal T_n$. For each $h$ choose an actual channel acting on tables sufficiently close to this unitary conjugation that the resulting branch maps on the fixed input and output tables have error at most $1/h$ in a fixed norm. This uses only continuity for that particular finite circuit. All steps act on tables by \eqref{eq:extended}. The resulting single sequence converges also beside each fixed reference power. This proves part 1.

\paragraph{Full states and arbitrary types.}
Under the hypotheses of part 2, $L_{\rm vis}\ge\pi$ and Theorem~\ref{th:main} give local tomography. The tables on powers are now faithful, so part 1 applies to all states and operations on powers. In particular an isolated map on powers determines every placement.

For a type $X$ choose a physical identification $XZ\simeq A^a$. Encode by appending a fixed pure state of $Z$ and decode by discarding $Z$. The states with this $Z$ marginal form a face and are products. Indeed every nonzero conditional on $Z$ from an outcome on $X$ has the same normalized state by extremality, so tomography gives factorization. Take a relative interior point of the face. It dominates a small multiple of each state on its support, which therefore belongs to the face. Conversely the segment from any member of the face to the interior point extends a little farther inside the face, so the member is supported there. Thus $X$ is identified with all states on the support.

A product of encodings maps the state span onto the Hermitian space on the tensor product of the supports, by tomography and the span of independent states. Encoding after decoding fixes this whole span, hence every density matrix on the joint support has a physical preimage. Maps between two encodings of the same type are implemented by decoding and re-encoding between powers. They and their inverses on the supports are completely positive and trace preserving, hence unitary identifications by the Kraus argument above. They compose consistently since decoding after encoding is identity on the type. This gives compatible tensor coordinates up to unitary conjugation. Placing any event between input decoding and output encoding proves complete positivity.

Finally an instrument on supports can be extended to one on the ambient powers by compression onto the input support and an arbitrary fixed output in one branch on its orthogonal complement. Apply part 1, encode the input and decode the output. Convergence with arbitrary fixed references follows by encoding their complements as well. A completely positive map scales down to a trace-nonincreasing one and can then be completed by a failure branch. This proves the assertion on closed cones.

For the converse, on a quantum pair let $S$ be the Hilbert space interchange. Conjugation by $\exp(-itS/2)$, $0\le t\le\pi$, has frequencies $0,\pm1$ and ends in structural exchange. Its length is $\pi$ at every width.
\end{proof}

\section{Exact control and shortest paths}\label{sec:exact}
Theorem~\ref{th:quant} permits a sequence of noisy channels to approximate a unitary. For exact control it matters whether the approximating channels can themselves be chosen unitary. Exact readout poses a separate requirement.

\begin{theorem}[Exact control]\label{th:exact}
Under the hypotheses of part 2 of Theorem~\ref{th:quant}, the following are equivalent.
\begin{enumerate}
\item Every unitary conjugation on every power is an actual channel.
\item Actual unitary conjugations on the pair are dense in all pair unitary conjugations.
\item Some finite family of actual pair channels of absolute real determinant one has no common nonzero proper real invariant subspace in $\ker u_{A^2}$.
\end{enumerate}
All finite quantum instruments between the given types are actual tests if and only if these equivalent conditions hold and some power admits a perfectly distinguishable pair of states. In condition 3, joint irreducibility along one of the isolated short exchanges suffices.
\end{theorem}
\begin{proof}
A channel of absolute determinant one maps the base onto itself by volume on the normalization hyperplane. The inverse is a limit of positive powers in the compact group of base automorphisms, hence completely positive. Thus these channels are exactly the available unitary conjugations. The first assertion implies the second and the second implies the third by simplicity of the adjoint representation of the projective unitary group. Finite selection follows by compactness of the finite union of real Grassmannians of proper nonzero subspaces. Each invariance condition is closed.

Assume the third assertion. The compact closure of all actual pair conjugations is a group by recurrence. It contains the nonconstant continuous path of an exchange, so has nonzero Lie algebra. Identifying this algebra with a space of traceless Hermitian generators, it is invariant under the finite family. Irreducibility gives the entire algebra and hence density. On every larger power, actual conjugations are also dense by placement and the unitary generation argument of Section~\ref{sec:quant}.

We give a proof for rectifiable paths of the semigroup step in \cite[Lemma~8]{qr09}. The use of an open set is related to exact universality without inverses \cite{harrow}. On each power of at least two sites let $\mathcal S$ denote the dense semigroup of actual conjugations in the projective unitary group $G$. It contains a nonconstant rectifiable path, by placing one isolated short exchange. Its physical placement now agrees with the tensor placement on all widths. In orthogonal coordinates the chord norm is bounded by angular length. Parametrize by arc length to obtain a Lipschitz curve $c$ in $\mathcal S$. Absolute continuity gives an interior point $s$ of differentiability with $X=c'(s)c(s)^{-1}\ne0$.

Let $l=\dim G$. For fixed $g_i\in\mathcal S$ consider
\[
                F(t_1,\ldots,t_l)=g_1 c(t_1)\cdots g_l c(t_l).
\]
At $(s,\ldots,s)$ the right-translated derivative columns are $\operatorname{Ad}_{g_1c(s)\cdots g_{i-1}c(s)g_i} X$. They can be made a basis by choosing the $g_i$ successively, since the adjoint orbit spans and each prescribed prefix times $\mathcal S$ is dense. In local coordinates around this point and its image the map is $Ah+o(\|h\|)$ with $A$ invertible. It covers a neighbourhood of zero. Indeed for small radius and sufficiently small target $y$, the continuous map $h\mapsto A^{-1}(y-(F(h)-Ah))$ in these coordinates preserves the closed ball, so has a fixed point. Thus $\mathcal S$ contains an open set $O$. For $g\in G$ choose $s'\in\mathcal S\cap gO^{-1}$. Then $g\in s'O\subseteq\mathcal S$. To implement a single-site conjugation, apply it tensored with identity on a pair and discard the extra site. This proves condition 1. The statement about one exchange follows by the same finite selection on Grassmannians.

If all instruments are actual, these include unitary channels and a projective test perfectly distinguishing two states. Conversely, for a perfectly distinguishable pair the binary readout effect has eigenvalues zero and one. Use orthogonal eigenvectors as flags with one copy per bit in the dilation above. All required unitaries are actual by condition 1, so the construction is exact, including the encodings and decodings.
\end{proof}

\paragraph{Perfect readout cannot be inferred from exact unitaries.}
We give a finite-circuit version of the readout obstruction in \cite[Section~8]{qr20}. On qubit powers allow all preparations and all unitaries, discard, and a destructive binary readout with effect $\operatorname{diag}(1/4,3/4)$ and its complement. Generate finite circuits with classical control as in Section~\ref{sec:main}. Rotations of the readout separate site states and products separate joint states. An ordinary partial swap is available. Yet on any nonzero state either outcome has strictly positive probability. On a finite decision tree every branch with nonzero classical weights and possible classical instructions therefore occurs on every input, by induction. Coarse graining cannot give perfect discrimination of two inputs. Here conditions 1--3 hold but a sharp binary test is unavailable.

\begin{proposition}[Minimum length]\label{prop:min}
On an ordinary complex pair, any continuous path of unitary conjugations from identity to swap of length $\pi$ has the form
\begin{equation}\label{eq:min}
               \Ad_{\exp(i\sigma a(t) S/2)},\qquad \sigma\in\{-1,1\},
\end{equation}
where $a(t)$ is the length traversed up to $t$ and $S$ is the Hilbert swap. In particular no such path is irreducible on differences. In full quantum theory irreducible exchange paths have infimum length $\pi$.
\end{proposition}
\begin{proof}
For fixed phases, uniqueness here is closely related to the spectral-norm result in \cite[Corollary~2.2]{minimal}. We give an argument directly for continuous projective paths, including the phase choice and possible pauses. For a unitary $U$ put
\[
            D(U)=\min_{|z|=1}\ \max_{\lambda\in\operatorname{spec}(zU)}
                         |\operatorname{Arg}\lambda|.
\]
Before minimizing this maximum is the greatest spherical displacement on the complex unit sphere with its real metric. Hence $D$ is subadditive under products. Near the projective identity $2D(U)=a(\Ad_U)$, because the spectrum fits in a short arc and the conjugation angles are all pairwise differences. Fine subdivision shows that $D$ of the relative unitary on any subpath is at most half its length.

At an intermediate time let $a=a(t)$ and $b=\pi-a$. Choose phases of representatives $V$ of the path point and $W$ of $V^*S$ so their maximal eigenangles are at most $a/2$ and $b/2$. Then $VW$ is a phase times $S$ with maximum angle at most $\pi/2$. Its opposite eigenvalues force $VW=\sigma i S$. For every unit eigenvector $S\xi=\lambda\xi$ the successive points $\xi,V\xi,VW\xi$ have distances at most $a/2,b/2$, since $V$ is unitary. The endpoints have distance $\pi/2$. Equality places $V\xi$ on the unique short arc at distance $a/2$, giving $V\xi=\exp(i\sigma\lambda a/2)\xi$. The sign is common throughout the open range $0<a(t)<\pi$, by continuity and distinctness of the two possible projective paths there. This proves \eqref{eq:min}. The traceless part of $S$ is fixed.

Prepend arbitrarily short out-and-back excursions along a basis of traceless pair Hamiltonians to an ordinary partial swap. A common invariant real subspace would be invariant under all their commutators by differentiation, so is trivial or full. The excess length can be made arbitrarily small.
\end{proof}

\paragraph{A short path with missing exact gates.}
For the counterexample of \cite[Proposition~20]{qr11}, use all preparations on qubit powers but allow only partial swaps, permutations, discard, destructive computational measurements, randomization and finite classical control. Measurements separate states. Indeed a small partial swap with an independent input $\rho$ and discard of that port gives generator $-i[\rho,\cdot]$ with the time convention $\exp(-itS)$. Repetition approximates arbitrary one-qubit rotations, so product measurements in arbitrary bases are approximable. Every strict probability difference survives a sufficiently close approximation.

A finite implementation of the Hadamard conjugation would supply a deterministic programmable processor. Prepare all ancillary states, including all alternatives in its finite decision tree, in a bank and discard unused entries. With preparations externalized the remaining processor is covariant under $Z_s=\operatorname{diag}(1,e^{is})$ on every qubit. Rotating the bank would program infinitely many distinct conjugations by $Z_s H_{\rm Had}Z_s^*$. This violates program orthogonality \cite{nc14}. Indeed purity of the output of a unitary channel permits taking a pure program from each mixed program's decomposition. An isometric dilation on a pure program has output $U\xi\otimes e_U$ with environment independent of $\xi$ by linearity. For two programs their inner product times $I$ must equal $\langle e_U,e_V\rangle U^*V$, forcing orthogonality for distinct conjugations. The bank is finite dimensional.

\section{Boundaries and counterexamples}\label{sec:sharp}

\subsection{Dropping the condition on the table}
Use a qubit at each site with number operator $|1\rangle\langle1|$. Allow states invariant under the same phase rotation on all sites and all covariant quantum instruments, as in symmetry restrictions of the kind studied in \cite{twirl}. Invariant effects separate invariant states, and each single-site effect is diagonal. The two states with vectors
\[
             (|01\rangle\pm i|10\rangle)/\sqrt{2}
\]
therefore agree on all product statistics. The partial swap $\exp(-itS/2)$ commutes with the symmetry. At $t=\pi/2$ it takes the two rays to the distinct basis rays $|01\rangle$ and $|10\rangle$. Thus \eqref{eq:aut} fails. At $t=\pi$ the operation is structural exchange. On every width its length is at most $\pi$ by restriction, and at least $\pi$ because it interchanges two distinct diagonal inputs. Even the minimum length does not suffice without a condition on the intermediate motion.

\subsection{Hidden states first appearing at any width}
\begin{proposition}\label{prop:major}
For every $k\ge2$ there is a theory with $m=4$ and a common exchange satisfying \eqref{eq:aut} for which
\begin{equation}\label{eq:family}
 d_n=4^n\sum_{a\ge0}\binom{2n}{2ka},
 \qquad L_{\rm vis}=\pi,\qquad
 L_n=\begin{cases}\pi&2\le n\le k,\\2\pi&n\ge k+1.\end{cases}
\end{equation}
In particular $d_2=32$ for $k=2$. There is also a theory with hidden states on a pair and $L_{\rm vis}=\pi$ but $L_n=L_2=3\pi$ for every $n\ge2$.
\end{proposition}
\begin{proof}
We adapt the Majorana formalism \cite{bravyi40,fermion40} and extend the examples of \cite[Section~68.1]{unified}. We specify the composition rules since only certain degrees are allowed. Each site has a visible qubit and $b$ Majorana generators, where $b=2$ or $4$. On $n$ sites represent the $bn$ generators on $bn/2$ hidden qubits by
\[
 c_{2j-1}=Z_1\cdots Z_{j-1}X_j,\qquad c_{2j}=Z_1\cdots Z_{j-1}Y_j
\]
in terms of Pauli matrices. They are Hermitian and obey $\{c_i,c_j\}=2\delta_{ij}I$. For an ordered subset $J$ in the fixed index order define $G_J=i^{a(a-1)/2}\prod_{j\in J}c_j$, $a=|J|$. These Hermitian involutions form an orthogonal matrix basis. Every nonempty word anticommutes with some generator, inside its support for even degree and outside for odd degree. Distinct words multiply to a scalar times a nonempty word.

Choose an even integer $s>b$. Allow the real span of $D\otimes G_J$ for visible Hermitian $D$ and $|J|$ divisible by $s$. The states are all positive semidefinite matrices of trace one in this span. Allow destructive tests by positive matrices in the span summing to identity. The identity is interior relative to the positive cone in the span. Small perturbations of half the identity separate states, and the visible qubit supplies a flag. With $b=2,\ s=2k$ the basis count gives \eqref{eq:family}. On any single site only degree zero survives, so $\pi_n$ is the hidden partial trace in visible matrix coordinates. For any allowed nonempty support at the first excess the states
\[
          \omega\otimes 2^{-bn/2}(I\pm G_J)
\]
have identical product statistics but are perfectly distinguished by the two sign projections. Here $\omega$ is a visible density matrix.

\paragraph{Composition.}
Concatenate the Majorana lists for independent inputs, multiplying the hidden words in list order. For even words the extra Pauli $Z$ strings cancel, giving the ordinary tensor product in consecutive registers. Degrees add on disjoint lists. Relabelling permutes the generators and the visible sites, including the sign for reordering a word. Interchanging words of degrees $a,a'$ contributes $(-1)^{aa'}$, so even words on separate lists commute. The sign of any reordering depends only on the inverted pairs.

For a destructive outcome on the first list, on a product $AB$ of ordered Clifford monomials (without the Hermitian phase) use trace contraction on $A$ and retain $B$, carrying along the usual visible contraction. If $B$ is even this is ordinary partial contraction. If $B$ is odd in an allowed word, $A$ is odd too. The extra parity string on the first list has even degree, so contraction against any allowed effect vanishes in both descriptions. This proves positivity. Orthogonality requires an internal support matching one in the effect, leaving a degree divisible by $s$. This argument includes discard and works after relabelling.

Allow visible unitary conjugations and plane rotations of the Majorana generators on the active sites. Such rotations are implemented by conjugation with $\exp(t c_i c_j/2)$ and preserve degree. Indeed a product of mutually orthogonal generators equals its antisymmetrization, so each degree transforms by the corresponding exterior power. Because $b$ is even, permutation of site blocks is an orientation-preserving rotation. Generate operations by these primitives with the stated circuit rules. On full complex coefficient spaces extend insertion and contraction by the ordered monomial rules just given. These maps preserve degree modulo $s$, in particular parity. Agreement with matrix partial contraction is needed only on physical inputs. Thus applying disjoint maps to the factors of a word in either order gives the same reordering signs, including for maps changing the number of sites. This verifies interchange on mixed supports, which need not be spanned by independent allowed states. Composition and positivity on spectators follow from the primitive constructions. At fixed ports the maps on the full coefficient spaces also give a finite-dimensional representation of the circuits.

\paragraph{Lengths.}
For two chosen sites denote the corresponding difference generators by $v_l=(c_{1,l}-c_{2,l})/\sqrt2$, $1\le l\le b$, using site and within-site indices. The exchange is conjugation by
\begin{equation}\label{eq:maj}
         \exp(-itS/2)\prod_{a=1}^{b/2}\exp(t v_{2a-1}v_{2a}/2)
                      \qquad(0\le t\le\pi),
\end{equation}
with $S$ the visible swap. The commuting hidden rotations negate all differences at the endpoint and fix their orthogonal complement. This is structural exchange on every word. The table sees only the visible partial swap at every time.

For $b=2$ the hidden rotation acts on one plane. In exterior degree $r$ the frequencies $+1,-1$ each have multiplicity $\binom{2n-2}{r-1}$, obtained by taking one vector from that plane. All remaining frequencies are zero. Among positive degrees divisible by $2k$ the nonzero frequencies occur exactly for $n\ge k+1$. Adding the visible frequencies $0,\pm1$ proves \eqref{eq:family}. For $b=4,\ s=6$ there are two rotating planes. Already on a pair one may take a frequency $+1$ direction from each plane and four fixed directions, giving frequency $+2$ in degree six. This persists on larger registers and no greater hidden frequency occurs. Thus the full length is always $3\pi$, although the table length is $\pi$. In particular $L_2+\pi$ cannot replace $L_{\rm vis}+\pi$ in \eqref{eq:gap}.
\end{proof}

\paragraph{A nontrivial site is needed.}
Omit the visible qubit in the two-generator construction. Then $m=1$, the table motion is constant, and the lengths are at most $\pi$ at every width. At $k$ sites the two signs are still perfectly distinguishable jointly. A bit readable somewhere in the theory would not by itself ensure the hypothesis $m>1$.

\subsection{A second complex factor at equality}
The example of \cite[Section~69.11]{unified} separates the two conclusions. Take two species of qubit per site and, at every width, the convex hull of products of arbitrary quantum states across the two species. Allow ordinary operations within each species and classical control. Product effects separate the full state span and dimensions multiply. Exchange the two species in succession, each by a partial swap of length $\pi$. The total length is $2\pi$ at every width. Yet the single-site extreme points are precisely products of pure qubit states, a manifold of real dimension four. A complex matrix cone with the same span dimension $16$ would have pure manifold $\mathbb{CP}^3$ of real dimension six. Thus local tomography survives but the single matrix conclusion fails.

\section{Scope and further questions}
Even the whole isolated channel path cannot bound the full motion. In \eqref{eq:maj} take $b=2$, $k=2$ and replace $t$ in the hidden factor alone by $(2a+1)t$ for an integer $a\ge0$. The endpoint is unchanged. The hidden plane acts trivially at width two, yet $L_3=(2a+2)\pi$ by the same frequency count.

A bound on the full generator can suffice. If an absolutely continuous path obeys
\[
        \dot P_N(t)P_N(t)^{-1}=\sum_a b_a(t)(C_{a,t}-D_{a,t})
\]
on the full space, with channels $C_{a,t},D_{a,t}$ and integrable coefficients, then $L_N\le2\int\sum_a|b_a(t)|\,dt$. Indeed channels contract the base norm whose unit ball is the convex hull of the base and its negative. This bounds the spectral radius of the generator. In invariant Euclidean coordinates that radius is the speed, giving the claim by integration. A fit on independent inputs alone cannot certify the bound.

Theorem~\ref{th:main} uses two extra sites. Proposition~\ref{prop:major} forces at least one. Can the local generators be lifted without losing the second site? We also leave open quantitative bounds under approximate kernel invariance.

\paragraph{Reproducibility.}
The Python script checks Lie algebra ranks, single-delay sampling, noisy readout, the phase example, small Majorana matrices and exterior-power counts through eighteen sites.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with the development and checking of the proofs and examples, literature searches, numerical tests, drafting, simulated referee critiques, revision and \LaTeX{} preparation.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\end{document}